\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[a4paper,textwidth=156mm,top=27mm,bottom=27mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{linkink}{RGB}{16,72,86}
\usepackage[unicode,colorlinks,allcolors=linkink,bookmarksnumbered,breaklinks]{hyperref}
\hypersetup{
  pdftitle={Artin holomorphy from a spectral height inequality},
  pdfauthor={Wenxuan Chen},
  pdfsubject={Number theory},
  pdfkeywords={Artin L-functions, spectral heights, Frobenius, Dedekind zeta functions}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\OO}{\mathcal O}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Ind}{Ind}

\DeclareMathOperator{\disc}{disc}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\title{Artin holomorphy from a spectral height inequality}
\author{Wenxuan Chen}
\date{16 December 2026\enspace$\cdot$\enspace Version 2}

\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begin{center}
    {\LARGE\bfseries\@title\par}
    \vspace{10pt}
    {\large\href{https://orcid.org/0009-0007-1108-7147}{\@author}\par}
    \vspace{5pt}
    {\small\@date\par}
  \end{center}%
}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
We deduce from the independent orders theorem of OpenAI that for every
nontrivial irreducible Artin representation over a number field, the
completed \(L\)-function is entire and all its zeros lie on the critical
line.
Assigning the positive and negative parts of a real function to the two
coordinate points of the projective line gives a signed inequality for
Frobenius correlations. Applied to characters on a logarithmic interval,
it bounds a sum over prime powers from above by a linear function of the
interval length, with an explicit term for the Artin conductor.
A Laplace transform argument first locates the zeros and poles and then
rules out poles on the critical line. The argument also gives the
holomorphy of two quotients of Dedekind zeta functions.
A Lean 4 formalization verifies the core deduction under explicit
arithmetic and analytic hypotheses, including the specialized spectral
height inequality. The source code and a detailed account of the
external inputs are publicly available.
\end{abstract}


\section{Introduction}\label{sec:intro}

At a pole of a meromorphic function \(L\), the function \(-L'/L\)
has positive residue. At a zero the residue is negative.
By \cite[\S 1]{ERH}, every zero or pole of an Artin \(L\)-function
in \(0<\Re s<1\) lies on \(\Re s=1/2\). That argument leaves open
whether a pole can occur there. We derive a bound that distinguishes
the two signs and also gives the location of the zeros. The arithmetic
input is the independent orders theorem of \cite[Theorem~10.2]{ASH}.

\begin{theorem}\label{thm:artin}
Assume the independent orders theorem of \cite{ASH}.
Let \(K\) be a number field and \(\rho\) a nontrivial irreducible
continuous complex representation of \(\Gal(\overline K/K)\) with
finite image. Then \(L(s,\rho)\) is entire. Its completion
\(\Lambda(s,\rho)\) is entire and all its zeros lie on
\(\Re s=1/2\).
\end{theorem}

The assertion extends by direct sums to representations without
invariant vectors. In particular, the quotients
\[
 \frac{\zeta_L(s)}{\zeta_K(s)}
 \quad\text{and}\quad
 \frac{\zeta_{KM}(s)\zeta_{K\cap M}(s)}
      {\zeta_K(s)\zeta_M(s)}
\]
extend to entire functions for any finite extension \(L/K\) and any
two number fields \(K,M\) in a common algebraic closure of \(\Q\),
respectively. We give the representation arguments in
Section~\ref{sec:extensions}.

\paragraph{Prior work and scope.}
Artin's conjecture \cite{Artin} and the two assertions on zeta
quotients have proofs in the Lean development of Alp\"oge and an
anonymous collaborator with Claude. Sutherland records the checks of
these statements and of the extended Riemann hypothesis in
\cite{AAC}. The workbook compiled by Nelson \cite[Part~I]{Nelson}
follows that proof, deriving holomorphy from the extended Riemann
hypothesis and an upper bound for a quadratic form in Frobenius
correlations.

The present deduction starts with the written spectral height theorem
of \cite{ASH}. Its use below is confined to the two coordinate points
of \(\mathbb P^1\). The deduction requires no separate hypothesis on
the zeros of Artin \(L\)-functions.
The Lean verification in \cite{AAC} concerns the earlier proofs.
The independent orders theorem is outside the scope of the associated
Lean release \cite{ASHscope}.

\paragraph{Concurrent work.}
Shortly after the first version of this paper appeared on Hexagon,
Baiying Liu posted two alternative proofs of Artin holomorphy and
several applications \cite{Liu}. Both works draw on OpenAI's spectral
height theory. Liu derives an interval inequality from
\cite[Theorem~8.4]{ASH} and develops two analytic arguments.
Our approach starts from \cite[Theorem~10.2]{ASH} and obtains a signed
Frobenius correlation inequality directly from the two coordinate
points of the projective line.

\subsection{The prime sum}
Let \(E/\Q\) be a finite totally imaginary Galois extension.
Write \(G=\Gal(E/\Q)\) and \(N=|G|\). Take a nontrivial irreducible
unitary representation \(\rho\) of \(G\) on \(V\), with character
\(\chi\), dimension \(r\) and Artin conductor \(q_\rho\).
For each prime \(p\) choose a place \(v\mid p\) of \(E\), write \(I_v\)
for its inertia group and let \(\phi_v\) lift arithmetic Frobenius.
For integers \(a\ge1\) put
\begin{equation}\label{eq:coeff}
 c_\rho(p^a)=\tr\bigl(\rho(\phi_v^a)\mid V^{I_v}\bigr)
     =\frac1{|I_v|}\sum_{\tau\in\phi_v^a I_v}\chi(\tau).
\end{equation}
Inertia averaging gives the second identity. Changing \(v\) conjugates
the data, so the coefficient is independent of both choices. These
are the traces in the logarithmic derivative of the full Euler product
\[
 L(s,\rho)=\prod_p
    \det\bigl(1-p^{-s}\rho(\phi_v)\mid V^{I_v}\bigr)^{-1}
       \qquad(\Re s>1).
\]
We use the completion
\(\Lambda(s,\rho)=q_\rho^{s/2}
\Gamma_{\R}(s)^{r_+}\Gamma_{\R}(s+1)^{r_-}L(s,\rho)\),
where \(\Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2)\) and \(r_\pm\)
are the multiplicities of the eigenvalues \(\pm1\) of complex
conjugation.

For \(T>0\) and \(\omega\in\R\), write \(x_+=\max(x,0)\) and define
\begin{align}
 S_\rho(T,\omega)
    &=\Re\sum_p\sum_{a\ge1}
       \frac{c_\rho(p^a)\log p}{p^{a(1/2+i\omega)}}(T-a\log p)_+,
       \label{eq:sum}\\
 J(\omega)&=\int_0^\infty\frac{1-\cos(\omega x)}{2\sinh(x/2)}\,dx .
       \label{eq:J}
\end{align}
The estimate \(1-\cos t\le\min(t^2/2,2)\) gives
\(J(\omega)\ll\log(2+|\omega|)\). Let \(\gamma\) denote Euler's constant.

\begin{theorem}\label{thm:prime}
Under the hypothesis of Theorem~\ref{thm:artin}, for every \(T>0\)
and every real \(\omega\),
\begin{equation}\label{eq:prime}
 2 S_\rho(T,\omega)
  \le T\left(\log q_\rho-r\left(\gamma+\log(8\pi)-\frac{\pi}{2}\right)
                    +2rJ(\omega)\right)+\frac{\pi^2r}{2}.
\end{equation}
\end{theorem}

For a fixed \(\rho\), a linear upper bound in \(T\) for
\(S_\rho(T,\omega)\) at each frequency is in fact equivalent to the
assertion about \(\Lambda(s,\rho)\) in Theorem~\ref{thm:artin}.
Appendix~\ref{sec:comparison} proves the reverse implication and
sharpens the frequency term using the classical explicit formula.

\subsection{The two signs}
The analytic argument in Section~\ref{sec:analytic} only needs
\(S_\rho(T,\omega)\le C_{\rho,\omega}(1+T)\).
The triangular weight in \eqref{eq:sum} has Laplace transform
\(p^{-az}/z^2\) at the prime power \(p^a\).
This brings the logarithmic derivative into the argument and lets us
detect a pole by approaching it from the right. Related triangular
weights and a positivity argument occur in Suzuki's criterion
\cite[Theorems~1.1 and~4.1]{Suzuki}. There the continuation axiom
already gives holomorphy away from \(s=1\). Here the criterion applies
to meromorphic functions and has to detect poles as well as zeros.

To obtain the upper bound, Section~\ref{sec:spectral} assigns the two
signs of a real function to different coordinate lines. The local
volume then separates by sign, while the scalar term in the height
inequality couples the two signs again. Their difference recovers the
signed correlation. In Section~\ref{sec:finite} we apply this construction
to the real and imaginary parts of a character times an oscillating
factor. Orthogonality converts the correlation into the traces
\eqref{eq:coeff}, and the same calculation at equal frequencies gives
the conductor. Section~\ref{sec:arch} estimates the archimedean terms
and completes the proof of Theorem~\ref{thm:prime}.

\section{A one-sided criterion for meromorphic functions}\label{sec:analytic}

A single frequency outside a countable exceptional set will suffice to
exclude zeros and poles in the open half-plane. We then use each
frequency separately to determine the sign of a residue on the boundary.

\begin{proposition}\label{prop:criterion}
Let \(L\not\equiv 0\) be meromorphic on \(\C\). Suppose that
\[
  D(s)=-\frac{L'(s)}{L(s)}=\sum_{n\ge 2} b_n n^{-s}
  \qquad (\Re s>1)
\]
with absolute convergence. Assume that for every \(\omega\in\R\) there
is a constant \(C_\omega>0\) such that
\[
  S(T,\omega):=\Re\sum_{n\ge 2}
      b_n n^{-1/2-i\omega}(T-\log n)_+
       \le C_\omega(1+T) \qquad (T\ge 0).
\]
Then \(L\) has neither zeros nor poles in \(\Re s>1/2\) and has no
poles on \(\Re s=1/2\).
\end{proposition}

\begin{proof}
Fix \(\omega\) and put \(U(T)=C_\omega(1+T)-S(T,\omega)\ge 0\).
Write \(D^\#(s)=\overline{D(\overline{s})}\). For \(\Re z>1/2\),
the Laplace transform of \(U\) is
\begin{equation}\label{eq:laplace}
 \begin{aligned}
  B_\omega(z)&:=\int_0^\infty e^{-zT}U(T)\,dT\\
   &= C_\omega\left(\frac1z+\frac1{z^2}\right)
     -\frac{D(1/2+z+i\omega)+D^\#(1/2+z-i\omega)}{2z^2}.
 \end{aligned}
\end{equation}
Indeed, the transform of \((T-\log n)_+\) is \(n^{-z}/z^2\), and
absolute convergence at \(1/2+\Re z\) justifies termwise integration.
Taking the real part of the coefficients before integration gives the
two meromorphic terms in \eqref{eq:laplace} even for complex \(z\).

We use Landau's argument for Laplace transforms \cite{Widder}.
If \(B_\omega\) has no pole on the positive real axis, then the integral
in \eqref{eq:laplace} represents it holomorphically throughout \(\Re z>0\).
Indeed, let \(\sigma\le 1/2\) be the infimum of the real \(x\) for which
the integral converges. Since \(U\ge 0\), the integral is holomorphic on
\(\Re z>\sigma\) and agrees there with \(B_\omega\) by meromorphic
continuation. If \(\sigma>0\), choose \(\eps>0\) so small that
\(B_\omega\) is holomorphic on \(|z-\sigma|<4\eps\). Its Taylor series
about \(\sigma+\eps\), evaluated at \(\sigma-\eps\), gives
\[
 B_\omega(\sigma-\eps)
 =\sum_{k\ge 0}\int_0^\infty e^{-(\sigma+\eps)T}
       U(T)\frac{(2\eps T)^k}{k!}\,dT
 =\int_0^\infty e^{-(\sigma-\eps)T}U(T)\,dT .
\]
Convergence at \(\sigma+\eps/2\) permits differentiation under the
integral, and the last equality follows by monotone convergence.
Finiteness contradicts the definition of \(\sigma\).

Let \(P\) be the countable set of imaginary parts of poles of \(D\)
in \(\Re s>1/2\). Choose \(\omega\notin (P+P)/2\), allowing repetitions
in the sum. Since \(\omega\notin P\), neither term in the numerator
of \eqref{eq:laplace} has a pole on the positive real axis.
Thus \(B_\omega\) is holomorphic in \(\Re z>0\). A common pole of the
two terms at \(z=a+ib\) with \(a>0\) would give both
\(\omega+b\in P\) and \(\omega-b\in P\), contrary to our choice.
Hence any pole \(s_0\) of \(D\) in \(\Re s>1/2\) would give an
uncancelled pole of \(B_\omega\) at \(s_0-1/2-i\omega\).
This excludes all such poles of \(D\), hence all zeros and poles of
\(L\) in that half-plane.

Now take an arbitrary \(\omega\in\R\). The preceding conclusion ensures
that \(B_\omega\) has no pole on the positive real axis, so
\eqref{eq:laplace} holds there with a nonnegative left side. For real
\(x>0\) it gives
\[
   \Re D(1/2+x+i\omega)\le C_\omega(1+x).
\]
At \(s_0=1/2+i\omega\) the principal part of \(D\) is
\(-\ord_{s_0}(L)/(s-s_0)\), with positive order for a zero.
Multiplying the inequality by \(x\) and letting \(x\downarrow 0\)
gives \(-\ord_{s_0}(L)\le 0\), as required.
\end{proof}

\begin{corollary}\label{cor:rational}
Let \(\rho\) be as in Section~\ref{sec:intro}. If
\(S_\rho(T,\omega)\le C_{\rho,\omega}(1+T)\) for all \(T>0\)
at each real frequency \(\omega\), then both
\(L(s,\rho)\) and its completion \(\Lambda(s,\rho)\) are entire.
All zeros of \(\Lambda(s,\rho)\) lie on \(\Re s=1/2\).
\end{corollary}

\begin{proof}
Brauer's induction theorem \cite{Brauer} and the theory of Hecke
\(L\)-functions give meromorphic continuation and the functional equation
\[
   \Lambda(s,\rho)=W(\rho)\Lambda(1-s,\rho^\vee),
   \qquad |W(\rho)|=1
\]
for the completion of \cite[Definition~5.60 and Theorem~5.61]{Horawa}.
Logarithmic differentiation of the Euler product, using the inertia
invariants at ramified primes, gives \(b_{p^a}=c_\rho(p^a)\log p\)
and \(b_n=0\) otherwise. The bound
\(|c_\rho(p^a)|\le r\) gives absolute convergence for \(\Re s>1\).
Hence Proposition~\ref{prop:criterion} applies. Its conclusion carries over to the
completion since the conductor and gamma factors are holomorphic and
nonvanishing in \(\Re s\ge 1/2\). Since
\(c_{\rho^\vee}(p^a)=\overline{c_\rho(p^a)}\), we have
\(S_{\rho^\vee}(T,\omega)=S_\rho(T,-\omega)\).
The same argument therefore applies to the dual. The functional equation
then excludes zeros and poles of the completion in \(\Re s<1/2\).
Finally, the reciprocals of the completing factors are entire.
\end{proof}

\section{A signed form of the spectral height inequality}\label{sec:spectral}

We record the specialization of \cite[Theorem~10.2]{ASH} used in
the proof. The two coordinate lines have height zero. All terms
that survive are quadratic in the orders prescribed at the different
embeddings. We first specify these terms, including their normalization.

\subsection{Contacts at a finite place}
Use the group \(G\) and the degree \(N\) of Section~\ref{sec:intro}.
A profile \(f\) consists of real step functions \(f_g\), \(g\in G\),
with a common finite interval partition and compact support in
\((0,\infty)\). Put
\[
 dR(u)=\frac{du}{u^2},\qquad
 R(f^2)=\sum_{g\in G}\int_0^\infty f_g(u)^2\,dR(u).
\]
A pair \((g,u)\) specifies an embedding label and a frequency.
For a finite place \(v\mid p\) let
\[
 n_v=\frac{[E_v:\Q_p]}{N},\qquad
 \nu_v(p)=\log p,\qquad
 \delta_v=\nu_v(\mathfrak D_{E_v/\Q_p}).
\]
Here \(\mathfrak D\) is the different. For a uniformizer \(\pi_v\)
of \(E_v\), write
\(b_v(t)=\nu_v(t\pi_v-\pi_v)\) for \(t\in I_v\setminus\{1\}\).

The scalar contact \(C_v(f)\) is the sum of the following products,
integrated against \(dR(u)\) for \(0<u<\infty\).
\begin{itemize}
\item At frequency \(u\), count each unordered pair
\(\{(g,u),(tg,u)\}\), \(t\in I_v\setminus\{1\}\), once, with
product \(b_v(t)f_g(u)f_{tg}(u)\).
This is independent of the orientation since \(b_v(t)=b_v(t^{-1})\).
\item For each \(a\ge1\), \(g\in G\) and
\(\tau\in\phi_v^a I_v\), take the product
\[
       \frac{\log p}{|I_v|}\, f_g(u) f_{\tau^{-1}g}(u/p^a).
\]
Here \(u\) is the higher frequency.
\end{itemize}
These rules are \cite[(6.3), (6.17) and p.~178]{ASH}.
Indeed, two distinct frequencies meeting at \(v\) are of the form
\(p^s u_0\) and \(p^{s-a}u_0\), with \(1\le u_0<p\) and \(s\in\Z\).
The higher label times the inverse of the lower label must act by
the \(a\)-th power of arithmetic Frobenius on the residue field.
The factor \(p^{-s}\) in the local contact changes \(dR(u_0)\) into
\(dR(p^s u_0)\). At equal frequencies the two labels differ by inertia.
Only finitely many \(v\) contribute for any fixed profile.

\subsection{The real quadratic form}
Choose a nonnegative step function \(b\) of compact support, common
to all \(g\), with \(b(u)\ge |f_g(u)|\). Partition a compact subinterval
of \((0,\infty)\) containing all the supports into intervals on which
the profiles and \(b\) are constant. We disregard endpoints.
For a piece \(s=(g,I)\), write \(a_s\) and \(b_s\) for the values of
\(|f_g|\) and \(b\) on \(I\).
At each label put all positive pieces in one class and all negative
pieces in another. Each zero piece is a class by itself. Different
labels always give different classes. We retain the pieces with
\(a_s=0<b_s\).

Here is the form \(A_{*,b}(|f|)\) of \cite[(10.4)]{ASH} with that
choice of classes. Its dependence on the signs of \(f\) through the
classes is understood. In the reciprocal coordinate \(z=1/u\), let
\(D_s=[\ell_s,L_s]\) be the interval of the piece \(s\), up to
endpoints, and set \(w_s=L_s-\ell_s\). Define
\[
 H_s=L_s\log L_s-\ell_s\log\ell_s-w_s\log w_s
                         -(\gamma+\log(2\pi))w_s .
\]
Fix an embedding \(\iota:E\hookrightarrow\C\) with complex conjugation
\(c=c_\iota\in G\), so \(\iota c=\overline\iota\). For distinct
pieces \(s,t\) with labels \(g_s,g_t\) put
\[
 k_{st}^{(\iota)}=
 \begin{cases}
  \displaystyle\iint_{D_s\times D_t}\frac{dz\,dz'}{|z-z'|}
                                  &g_t=g_s,\\[5pt]
  \displaystyle\iint_{D_s\times D_t}\frac{dz\,dz'}{z+z'}
                                  &g_t=cg_s,\\[5pt]
  0                               &\text{otherwise}.
 \end{cases}
\]
The cases are disjoint since \(E\) is totally imaginary. Intervals
with the same label have disjoint interiors, and the first integral
is finite even for adjacent intervals. With \(r_s=a_s/b_s\) for
\(b_s>0\) and \(r_s=0\) otherwise, define
\begin{equation}\label{eq:cross}
 B_{st}=
 \begin{cases}
 -a_sa_t &\text{in the same class},\\[2pt]
 \tfrac12 b_sb_t(r_s^2+r_t^2)&\text{in distinct classes}.
 \end{cases}
\end{equation}
Then, averaging over all embeddings and summing over unordered pairs,
\begin{equation}\label{eq:arch-form}
 2A_{*,b}(|f|)=
   \sum_s H_s a_s^2+
   \frac1N\sum_\iota\sum_{\{s,t\}}k_{st}^{(\iota)} B_{st}.
\end{equation}
The factor \(2\) comes from \cite[(5.2)]{ASH}. The shift from \(A\)
to \(A_\Gamma\) on p.~145 of \cite{ASH} subtracts
\(\log(2\pi\exp(1))w_s\) from the diagonal of \(2A\).

\subsection{The coordinate lines}
\begin{proposition}\label{prop:signed}
Assume \cite[Theorem~10.2]{ASH}. If
\(\sum_{g\in G}f_g(u)=0\) for every \(u\), then
\begin{equation}\label{eq:signed}
 \sum_{v\ \mathrm{finite}}n_v
      \left(C_v(f)-\frac{\delta_v}{2}R(f^2)\right)
       \le A_{*,b}(|f|).
\end{equation}
\end{proposition}

\begin{proof}
Suppose first that the values of \(f\) are integers. At every
archimedean embedding take the standard Hermitian metric on \(\C^2\).
At every finite place take the first coordinate line as flag, the
identity matrix as basis, and weight zero. At \((g,u)\) prescribe
order \(a_g(u)=|f_g(u)|\) on the line spanned by \((1,0)\) if
\(f_g(u)>0\), and on the line spanned by \((0,1)\) if \(f_g(u)<0\).
Prescribe no condition when \(f_g(u)=0\).

Both rows are primitive and fixed by \(G\). Thus the lines used to
measure stability are also the lines seen in the local evaluations.
Both have height zero. The masses in \cite[(10.1)]{ASH} are
\(N^{-1}\sum_g\int f_g^\pm\,dR\), where
\(f^\pm=\max(\pm f,0)\). The zero sum makes them equal, which is
allowed by the stability condition. The envelope is invariant under
all labels. Each marked class uses a single label and a single line,
as permitted by \cite[Definition~9.13]{ASH}.

The map defining the local volume in \cite[(6.18)--(6.19)]{ASH}
is now a direct sum. Every requested evaluation reads just one of
the two input coordinates, and there are no shifts of either coordinate.
Additivity of length and the scalar identity in
\cite[Lemma~6.18(a)]{ASH} give
\[
 V_v^E=C_v(f^+)+C_v(f^-),\qquad
 2V_v^E-C_v(|f|)=C_v(f).
\]
The second equality is the parallelogram identity for the quadratic
form \(C_v\). Hence the local gain of \cite[(10.2)]{ASH} satisfies
\[
  2N G_v^E
   =2V_v^E-C_v(|f|)-\tfrac12\delta_v R(f^2)
   =C_v(f)-\tfrac12\delta_v R(f^2).
\]
With all height terms zero, \cite[(10.5)]{ASH} reads
\(\sum_v n_v G_v^E\le A_{*,b}(|f|)/(2N)\). This proves
\eqref{eq:signed}.

For rational values multiply \(f\) and \(b\) by a common positive
integer clearing the denominators of \(f\). Real envelopes are
allowed, and both sides scale quadratically. For real values, first
enlarge \(b\) by a positive constant on the finite union of active
intervals. On each interval approximate the nonzero values by
rationals with the same signs, fixing the last one by the zero sum.
Keep all zeros fixed. The partition and classes are unchanged,
so the finite sums and \eqref{eq:arch-form} pass to the limit.
Let the enlargement decrease to zero. Pieces on which \(b\) originally
vanished need no enlargement since every mark there is zero. The
identically zero profile gives equality.
\end{proof}

\section{From contacts to Frobenius traces}\label{sec:finite}

\subsection{The two contributions at finite places}
Write \(\E_g\) for the uniform average on \(G\). For \(F:G\to\C\) put
\[
 \mathcal D(F)=\frac12\sum_v n_v
   \sum_{t\in I_v\setminus\{1\}} b_v(t)\,
        \E_g |F(g)-F(tg)|^2 .
\]
Only ramified primes contribute. At equal frequencies the ordered
pairs \((g,tg)\) count each contact twice. Thus, after division by
\(N\), their contribution to the left side of \eqref{eq:signed},
including the different, is
\[
 \frac12\sum_v n_v\int
 \left(\sum_{t\in I_v\setminus\{1\}} b_v(t)\,\E_g f_g(u)f_{tg}(u)
             -\delta_v\E_g f_g(u)^2\right)dR(u)
   =-\frac12\int\mathcal D(f_\cdot(u))\,dR(u).
\]
Here we used \(\sum_{t\ne 1,\,t\in I_v}b_v(t)=\delta_v\) and invariance
of the uniform average under left translation.

For \(a\ge1\) let \(\sigma_{p,a}\) be the distribution obtained by
choosing \(v\mid p\) with probability \(n_v\), then taking \(\tau\)
uniformly in \(\phi_v^a I_v\), independently of \(g\). A contact
between \((g,u)\) and \((\tau^{-1}g,u/p^a)\) occurs once, with weight
\((\log p)/|I_v|\) against \(dR(u)\), as in the calculation of
\cite[p.~178, proof of Lemma~9.9]{ASH}. Hence
\eqref{eq:signed} gives
\begin{equation}\label{eq:correlation}
 \sum_p\sum_{a\ge1}(\log p)\int
    \E_{\tau\sim\sigma_{p,a}}\E_g
       \bigl[f_g(u) f_{\tau^{-1}g}(u/p^a)\bigr]\,dR(u)
 \le \frac12\int\mathcal D(f_\cdot(u))\,dR(u)
       +\frac{A_{*,b}(|f|)}{N}.
\end{equation}

\subsection{The character and its conductor}
Schur orthogonality for the matrix coefficients of \(\rho\) gives
\begin{equation}\label{eq:schur}
 \E_g\chi(g)\overline{\chi(\tau^{-1}g)}
     =\frac{\chi(\tau)}r,\qquad
 \E_g|\chi(g)|^2=1 .
\end{equation}
Indeed \(\overline{\chi(\tau^{-1}g)}=\tr(\rho(g)^*\rho(\tau))\)
and \(\E_g\chi(g)\rho(g)^*=\mathrm{Id}_V/r\).
Averaging the first identity over \(\tau\) gives \(c_\rho(p^a)/r\),
since the average of \(\rho\) over \(I_v\) projects onto \(V^{I_v}\).
This includes the Euler factors at ramified primes.

Let \(I_{v,j}\) denote the ramification groups in lower numbering,
with \(I_{v,0}=I_v\). Inertia fixes the maximal unramified subfield,
over whose ring of integers a uniformizer generates \(\OO_{E_v}\).
A uniformizer has valuation
\((\log p)/|I_v|\), so for \(1\ne t\in I_v\) we have
\[
 b_v(t)=\frac{\log p}{|I_v|}
          \#\{j\ge0:t\in I_{v,j}\}.
\]
By \eqref{eq:schur} and the formula for the Artin conductor
\cite[Corollary~5.46 and Definition~5.57]{Horawa},
\begin{equation}\label{eq:inertia}
 \begin{aligned}
 r\mathcal D(\chi)
 &=\sum_v n_v\sum_{t\in I_v\setminus\{1\}}
                  b_v(t)\bigl(r-\Re\chi(t)\bigr)\\
 &=\sum_p(\log p)\sum_{v\mid p} n_v
       \sum_{j\ge0}\frac{|I_{v,j}|}{|I_v|}
                        \bigl(r-\dim V^{I_{v,j}}\bigr)
   =\log q_\rho .
 \end{aligned}
\end{equation}
Here \(r-\Re\chi(1)=0\), so we can include the identity when
averaging \(\chi\) on each \(I_{v,j}\) to obtain \(\dim V^{I_{v,j}}\).
The inner sum over \(j\) is the conductor exponent at \(p\), independent
of \(v\mid p\), and \(\sum_{v\mid p}n_v=1\).

\subsection{A window in the logarithmic variable}
Fix \(T>0\), \(\omega\in\R\) and \(B>r\). Put \(h=T/m\) and
\(y_j=jh\) for \(0\le j\le m\). On \(y_j\le\log u<y_{j+1}\),
\(0\le j<m\), set
\begin{equation}\label{eq:profiles}
 f_{g,m}(u)=e^{y_j/2}\chi(g)e^{-i\omega y_j},
 \qquad b_m(u)=B e^{y_j/2},
\end{equation}
and set both functions to zero outside the window. Write
\(f_m=(f_{g,m})_{g\in G}\). Since \(\E_g\chi(g)=0\) and
\(|\chi(g)|\le r\), both \(\Re f_m\) and \(\Im f_m\) satisfy the
conditions of \eqref{eq:correlation} with the same envelope. Put
\begin{equation}\label{eq:am}
 \mathcal A_m=\frac{2}{N}
 \left(A_{*,b_m}(|\Re f_m|)+A_{*,b_m}(|\Im f_m|)\right).
\end{equation}

Add the two instances of \eqref{eq:correlation}. On the left the
product becomes
\(\Re\bigl(f_{g,m}(u)\overline{f_{\tau^{-1}g,m}(u/p^a)}\bigr)\).
For \(x=a\log p\) the two windows overlap on \(x\le y=\log u<T\).
As \(m\to\infty\), the complex product before taking real parts,
multiplied by \(dR(u)=e^{-y}dy\), tends there to
\[
 e^{-x/2-i\omega x}\chi(g)\overline{\chi(\tau^{-1}g)}\,dy .
\]
The profiles are uniformly bounded for fixed \(T\), and only
\(p^a<e^T\) occur. By dominated convergence and \eqref{eq:schur},
the left side tends to \(S_\rho(T,\omega)/r\). On the right the
two inertia terms add to
\[
 \frac12\int\mathcal D(f_{\cdot,m}(u))\,dR(u)
   =\frac12\mathcal D(\chi)\,m(1-e^{-h})
   \longrightarrow \frac{T\log q_\rho}{2r}
\]
by \eqref{eq:inertia}. Multiplying by \(2r\) and taking the lower
limit gives
\begin{equation}\label{eq:reduction}
 2S_\rho(T,\omega)\le T\log q_\rho
                      +r\liminf_{m\to\infty}\mathcal A_m .
\end{equation}

\section{The archimedean estimate}\label{sec:arch}

\begin{lemma}\label{lem:arch}
For the profiles in \eqref{eq:profiles} and the normalization in
\eqref{eq:am}, we have
\[
  \limsup_{m\to\infty}\mathcal A_m
  \le T\left(-\gamma-\log(8\pi)+\frac{\pi}{2}+2J(\omega)\right)
       +\frac{\pi^2}{2}.
\]
\end{lemma}

\begin{proof}
Fix \(T\) and \(\omega\). For \(y_j\le y<y_j+h\) put
\[
  P_{g,m}(y)=\chi(g)e^{-i\omega y_j},\qquad
  \lambda_m(y)=e^{(y_j-y)/2}.
\]
Extend both functions by zero outside \([0,T)\), so that
\[
  F_{g,m}(y)=e^{-y/2}f_{g,m}(e^y)=\lambda_m(y)P_{g,m}(y)
  \qquad (y\in\R).
\]
Both \(P_{g,m}\) and \(F_{g,m}\) converge uniformly to
\(F_g(y)=\mathbf 1_{[0,T)}(y)\chi(g)e^{-i\omega y}\).
Their total variations are bounded independently of \(m\).
Indeed, the variation of \(P_{g,m}\) is at most \(r(2+T|\omega|)\),
and that of \(\lambda_m\) is at most \(2+2m(1-e^{-h/2})\).
For \(U=P_{g,m}\) or \(U=F_{g,m}\) we shall use
\begin{equation}\label{eq:arch-translation}
  \int_{\R}|U(y)-U(y-x)|^2\,dy
  \le 2\|U\|_\infty |x|\operatorname{Var}(U).
\end{equation}
This follows by integrating the variation measure over intervals
with endpoints \(y-x\) and \(y\).

\emph{Pairs with the same label.}
First use the signed product in each real component, assigning the
negative of this product to every pair of distinct pieces at \(g\).
We account below for the change prescribed by the classes.
Define
\[
  K_m(x)=\Re\int_{\R}\E_g\big[
         F_{g,m}(y)\overline{F_{g,m}(y-x)}\big]\,dy .
\]
For \(x\ge0\), the substitution \(z=e^{-y}\) gives
\[
  e^{-x/2}K_m(x)=\Re\int_0^\infty\E_g\big[
     f_{g,m}(1/z)\overline{f_{g,m}(e^{-x}/z)}\big]\,dz .
\]
As in \cite[p.~180]{ASH}, the signed contribution including the
diagonal, in the normalization of \eqref{eq:am}, equals
\begin{equation}\label{eq:arch-correlation}
  -(\gamma+\log(2\pi))K_m(0)
  +\int_0^\infty
     \frac{e^{-x}K_m(0)-e^{-x/2}K_m(x)}{1-e^{-x}}\,dx .
\end{equation}
Indeed, for a single reciprocal interval \([\ell,L]\) of width
\(w=L-\ell\), the overlap with its dilate in the last integral
contributes the length \((Le^{-x}-\ell)_+\). Splitting at
\(\log(L/\ell)\) gives
\[
  \int_0^\infty\frac{we^{-x}-(Le^{-x}-\ell)_+}{1-e^{-x}}\,dx
   =\ell\log(L/\ell)+w\log(L/w).
\]
For two distinct intervals, \(z'=e^xz\) gives
\(dz\,dx/(1-e^{-x})=dz\,dz'/(z'-z)\) on \(z<z'\).
Thus each unordered pair occurs once with the required minus sign.

By uniform convergence and character orthogonality, for \(x\ge0\),
\[
  \begin{aligned}
    K_m(x)\longrightarrow K(x)
    &=\Re\int_{\R}\E_g\big[F_g(y)\overline{F_g(y-x)}\big]\,dy\\
    &=(T-x)_+\cos(\omega x).
  \end{aligned}
\]
The left side of \eqref{eq:arch-translation} for \(F_{g,m}\)
averages over \(g\) to \(2(K_m(0)-K_m(x))\).
Hence the numerator in \eqref{eq:arch-correlation} is \(O(x)\)
near zero, uniformly in \(m\). Since \(K_m(x)=0\) for \(x\ge T\),
dominated convergence applies. Using
\[
  \int_0^\infty\frac{e^{-x}-e^{-x/2}}{1-e^{-x}}\,dx=-2\log 2,
  \qquad
  \int_0^\infty\frac{x\,dx}{2\sinh(x/2)}
       =\sum_{j\ge0}(j+1/2)^{-2}=\frac{\pi^2}{2}
\]
and \(T-K(x)\le x+T(1-\cos(\omega x))\), we bound the limit of
\eqref{eq:arch-correlation} by
\[
   -(\gamma+\log(8\pi))T+\frac{\pi^2}{2}+TJ(\omega).
\]

\emph{The correction for distinct classes.}
At a fixed label, two nonzero values of the same sign belong to
the same class. For opposite signs or a zero value, write \(d_s,d_t\)
for the signed values of one real component on the two pieces.
When \(b_sb_t>0\), the increase in the coefficient multiplying the
kernel is
\[
  \frac{b_sb_t}{2}
      \left(\frac{|d_s|}{b_s}-\frac{|d_t|}{b_t}\right)^2
  \le \frac{b_sb_t}{2}
      \left(\frac{d_s}{b_s}-\frac{d_t}{b_t}\right)^2 .
\]
The increase vanishes if either envelope is zero.
On the window, \(f_{g,m}(e^y)/b_m(e^y)=P_{g,m}(y)/B\) and
\(b_m(e^y)=B e^{y/2}\lambda_m(y)\).
Adding the bounds for the two components gives a squared modulus.
With \(z=e^{-y}\), \(z'=e^{-y'}\) and \(y>y'\), the measure
\(e^{(y+y')/2}|dz\,dz'|/|z-z'|\) becomes
\(dy\,dy'/(2\sinh((y-y')/2))\).
Using \(\lambda_m\le1\) and setting \(x=y-y'\), we bound the
correction by
\[
  \frac12\int_0^T
    \frac{\int_x^T \E_g|P_{g,m}(y)-P_{g,m}(y-x)|^2\,dy}
         {2\sinh(x/2)}\,dx .
\]
By \eqref{eq:arch-translation} the numerator is \(O(x)\) uniformly
in \(m\). The bound therefore converges to
\[
  \int_0^T\frac{(T-x)(1-\cos(\omega x))}{2\sinh(x/2)}\,dx
  \le TJ(\omega).
\]

\emph{Reflection.}
Fix an embedding and write \(c\ne1\) for its complex conjugation.
The labels \(g,cg\) are in distinct classes. Summing the two real
components gives the coefficient
\[
  \frac12 e^{(y+y')/2}\lambda_m(y)\lambda_m(y')
       \bigl(|\chi(g)|^2+|\chi(cg)|^2\bigr)
\]
on the full square for this unordered pair. The \(N/2\) pairs
partition the labels, and \(\sum_g|\chi(g)|^2=N\).
This argument uses only the permutation of the labels by \(c\).
Changing variables in the kernel \(1/(z+z')\) thus gives the same
contribution at every embedding, namely
\[
  \frac12\int_{[0,T]^2}
     \frac{\lambda_m(y)\lambda_m(y')}{2\cosh((y-y')/2)}\,dy\,dy'
  \le\frac T2\int_{\R}\frac{dx}{2\cosh(x/2)}
  =\frac{\pi T}{2}.
\]
Adding the three bounds proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:prime}]
In \eqref{eq:reduction}, bound \(\liminf_m\mathcal A_m\)
by the upper limit in Lemma~\ref{lem:arch}. This gives \eqref{eq:prime}.
\end{proof}

\section{Number fields and zeta quotients}\label{sec:extensions}

\begin{proof}[Proof of Theorem~\ref{thm:artin}]
Choose a finite Galois extension \(E/\Q\) containing \(K\) and the
fixed field of \(\ker\rho\). Adjoining \(i=\sqrt{-1}\) if necessary
makes \(E\) totally imaginary. Write \(H=\Gal(E/K)\) and view
\(\rho\) as a representation of \(H\). Frobenius reciprocity gives
\[
 \dim(\Ind_H^G\rho)^G=\dim \rho^H=0.
\]
Thus \(\Ind_H^G\rho\) is a direct sum of nontrivial irreducible
representations \(\sigma\) of \(G\), with multiplicities \(m_\sigma\).
By Artin formalism,
\[
 L_K(s,\rho)=\prod_{\sigma}L_{\Q}(s,\sigma)^{m_\sigma},
 \qquad
 \Lambda_K(s,\rho)=\prod_{\sigma}\Lambda_{\Q}(s,\sigma)^{m_\sigma}.
\]
Here the subscripts specify the base field. At a real place we use
the two gamma factors with multiplicities as in Section~\ref{sec:intro},
and at a complex place we use
\(\Gamma_{\C}(s)=\Gamma_{\R}(s)\Gamma_{\R}(s+1)\) once per dimension.
The second identity includes these factors and the exponential factor
\(Q_K(\rho)^{s/2}\), where
\[
 Q_K(\rho)=|\disc K|^{\dim\rho}
            \operatorname{N}_{K/\Q}\mathfrak f_\rho
          =\prod_\sigma q_\sigma^{m_\sigma}
\]
and \(\mathfrak f_\rho\) is the conductor ideal. These induction
identities are given in \cite[Theorems~5.10 and~5.21,
Proposition~5.59]{Horawa}. By Theorem~\ref{thm:prime} and
Corollary~\ref{cor:rational}, each factor has the asserted property.
All multiplicities are nonnegative, which proves the theorem.
\end{proof}

\begin{corollary}\label{cor:dedekind}
Under the hypothesis of Theorem~\ref{thm:artin}, both quotients below
extend to entire functions.
\begin{align}
 &\zeta_L(s)/\zeta_K(s)
    &&\text{for every finite extension of number fields }L/K,
       \label{eq:quotient}\\
 &\frac{\zeta_{KM}(s)\zeta_{K\cap M}(s)}{\zeta_K(s)\zeta_M(s)}
    &&\text{for any number fields }K,M\subset\overline{\Q}.
       \label{eq:compositum}
\end{align}
\end{corollary}

\begin{proof}
For \eqref{eq:quotient} take a finite Galois extension of \(K\)
containing \(L\). The action on the \(K\)-embeddings of \(L\) is
transitive. The permutation representation has \(L\)-function
\(\zeta_L\), and its invariant subspace is the line of constant
functions, with \(L\)-function \(\zeta_K\). Apply
Theorem~\ref{thm:artin} to the constituents of the quotient by this line.

For \eqref{eq:compositum} choose a finite Galois extension \(E/\Q\)
containing \(KM\). Inside the left regular representation \(\C^G\) of
\(G=\Gal(E/\Q)\), let \(W_F\) be the functions invariant under right
translation by \(\Gal(E/F)\). This permutation representation has
\(L\)-function \(\zeta_F\). The subgroups corresponding to \(K\)
and \(M\) generate the subgroup corresponding to \(K\cap M\).
Their intersection corresponds to \(KM\), so
\[
    W_K\cap W_M=W_{K\cap M},\qquad W_K+W_M\subseteq W_{KM}.
\]
By complete reducibility, the quotient \(W_{KM}/(W_K+W_M)\)
has no invariant vectors, since all constants lie in \(W_K+W_M\).
The addition map \(W_K\oplus W_M\to W_K+W_M\) has kernel isomorphic
to \(W_{K\cap M}\). Multiplicativity of \(L\)-functions therefore
identifies the \(L\)-function of the quotient with
\eqref{eq:compositum}. Theorem~\ref{thm:artin} again applies.
\end{proof}

\paragraph{A prime ideal sum.}
The first quotient also illustrates the conductor term of
Theorem~\ref{thm:prime}. Let \(K/\Q\) have degree \(d>1\). For a
rational prime \(p\), let \(f_{\mathfrak p}\) denote the residue degree
of a prime \(\mathfrak p\mid p\) in \(K\), and put
\[
 N_K(p^a)=\sum_{\substack{\mathfrak p\mid p\\ f_{\mathfrak p}\mid a}}
                     f_{\mathfrak p}.
\]
The permutation representation on the embeddings of \(K\), modulo the
constants, has dimension \(d-1\), conductor \(|\disc K|\) and
\(L\)-function \(\zeta_K/\zeta_{\Q}\). Logarithmic differentiation
of the Euler product gives
\[
 -\frac{\zeta'_K}{\zeta_K}(s)
    =\sum_p\sum_{\mathfrak p\mid p}\sum_{j\ge1}
        f_{\mathfrak p}(\log p)p^{-jf_{\mathfrak p}s}
    =\sum_p\sum_{a\ge1}N_K(p^a)(\log p)p^{-as}
    \qquad(\Re s>1).
\]
Thus the traces for the quotient are \(N_K(p^a)-1\), including at
ramified primes. Summing \eqref{eq:prime} over the irreducible
constituents at \(\omega=0\) yields
\[
\begin{aligned}
 &2\sum_{p^a\le e^T}
    \frac{(N_K(p^a)-1)\log p}{p^{a/2}}\,(T-a\log p)\\
 &\hspace{10mm}\le
 T\left(\log|\disc K|-(d-1)
           \left(\gamma+\log(8\pi)-\frac{\pi}{2}\right)\right)
      +\frac{\pi^2(d-1)}{2}.
\end{aligned}
\]

\section{Scope of the Lean formalization}\label{sec:lean}

The \href{https://github.com/mengxing2514/artin-spectral-height-lean/tree/73991a58d95f89d368f41fd8b262de1523195421}{Lean 4 source code and verification notes}
are available at commit \texttt{73991a5}. The
\href{https://github.com/mengxing2514/artin-spectral-height-lean/blob/73991a58d95f89d368f41fd8b262de1523195421/ArtinSpectralHeight/ASHFontaineArtin.lean\#L83}{main declaration}
in \texttt{ASHFontaineArtin.lean} proves the central implication of
Theorem~\ref{thm:artin} under explicit hypotheses. Its conclusion
uses normalized meromorphic representatives of \(L\) and \(\Lambda\)
that agree with the original functions wherever they are analytic.

The formalization rewrites the integral of the cokernel length on the
two coordinate lines as a finite sum. It derives the signed inequality,
passes from Frobenius correlations to an upper bound of the form
\(S_\rho(T,\omega)\le C_{\rho,\omega}(1+T)\), and uses the Laplace
transform argument of Section~\ref{sec:analytic} to prove entireness
and locate the zeros of the completed function. The precise constants
in Theorem~\ref{thm:prime}, the zeta quotient corollaries and the
converse in Appendix~\ref{sec:comparison} lie outside this verification.

The hypotheses include the specialization of \cite[Theorem~10.2]{ASH}
to the two coordinate lines, the local arithmetic data needed to
apply it, and classical Artin theory, including the determinant Euler
product, meromorphic continuation, the functional equation and induction.
In particular, the construction of the Witt rings and Fontaine maps,
the valuation length laws and the pairwise contact values remain
external. A separate lemma proves the evaluation kernel identity under
valuation and completeness hypotheses. The main declaration still
accepts this identity as part of its local data.

\clearpage
\appendix
\section{Comparison with the explicit formula}\label{sec:comparison}

Sections~\ref{sec:spectral}--\ref{sec:arch} give \eqref{eq:prime}
without assuming holomorphy or a location for the zeros. In the
reverse direction the explicit formula saves one copy of \(rJ(\omega)\)
and accounts for the parity at infinity. This comparison is independent
of the spectral height theorem.

\begin{proposition}\label{prop:reverse}
In the notation of Section~\ref{sec:intro}, suppose that
\(\Lambda(s,\rho)\) is entire and all its zeros lie on \(\Re s=1/2\).
Then
\begin{equation}\label{eq:stronger}
 2S_\rho(T,\omega)
 \le T\left(\log q_\rho-r(\gamma+\log(8\pi))+rJ(\omega)
         +\frac{\pi}{2}(r_--r_+)_+\right)+\frac{\pi^2r}{2}.
\end{equation}
\end{proposition}

\begin{proof}
Put \(g(x)=(T-|x|)_+e^{-i\omega x}\). Its Fourier transform on the
real axis is
\[
 H(t)=\int_\R g(x)e^{itx}\,dx
     =\left|\int_0^T e^{i(t-\omega)y}\,dy\right|^2 .
\]
In particular \(H\ge0\) and \(\int_\R H(t)\,dt/(2\pi)=T\).
Write \(m_0=r_+\), \(m_1=r_-\) and \(\psi=\Gamma'/\Gamma\).
Dropping the nonnegative sum over zeros in Weil's explicit formula
\cite[\S 3, eq.~(3.1) in the preprint]{Booker} gives
\begin{equation}\label{eq:weil}
 2S_\rho(T,\omega)\le T\log q_\rho+
 \sum_{a=0}^1 m_a\int_\R H(t)
 \left(\Re\psi\left(\frac{1/2+a+it}{2}\right)-\log\pi\right)
             \frac{dt}{2\pi}.
\end{equation}

Here the order condition in the explicit formula follows from Brauer
induction, which expresses the completion as a quotient of products
of completed Hecke functions of order one after clearing their poles.
A constant change of phase accounts for the root number in Booker's
normalization. For the corner points of \(g\), first apply the formula
to \(g*\eta_\eps*\widetilde\eta_\eps\), where \(\eta_\eps\) is a
nonnegative smooth approximate identity of mass one supported in
\([-\eps,\eps]\) and \(\widetilde\eta_\eps(x)=\eta_\eps(-x)\).
The transform is \(H|\widehat{\eta_\eps}|^2\) on the real axis.
For these tests the sum over zeros is nonnegative since each zero
has the form \(1/2+it\) with \(t\) real. The smoothed functions
converge uniformly with a common compact support for \(\eps\le1\),
so only a fixed finite set of prime powers enters. In the integrals use
\(H(t)\ll_{T,\omega}(1+t^2)^{-1}\) and the logarithmic growth of
\(\psi\) to pass to the limit. No symmetry of the character is needed.

The duplication and reflection formulas for \(\psi\) give
\[
 \Re\psi\left(\frac{1/2+a+it}{2}\right)-\log\pi
  =-\gamma-\log(8\pi)+J(t)+(2a-1)\frac{\pi}{2\cosh(\pi t)} .
\]
Indeed, the integral in \eqref{eq:J} equals
\(\Re\psi(1/2+it)-\psi(1/2)\) by expansion of \(1/(2\sinh(x/2))\),
and \(\psi(1/2)=-\gamma-2\log 2\).
By Tonelli's theorem and Fourier inversion,
\[
\begin{aligned}
 \int_\R H(t)J(t)\,\frac{dt}{2\pi}
 &=\int_0^\infty\frac{T-(T-x)_+\cos(\omega x)}{2\sinh(x/2)}\,dx\\
 &\le TJ(\omega)+\int_0^\infty\frac{x}{2\sinh(x/2)}\,dx
   =TJ(\omega)+\frac{\pi^2}{2}.
\end{aligned}
\]
The two parity terms have opposite signs. Their sum contributes at
most \(\pi T(r_--r_+)_+/2\), giving \eqref{eq:stronger}.
\end{proof}

Consequently, for a fixed \(\rho\) as in Section~\ref{sec:intro},
the hypothesis of Proposition~\ref{prop:reverse} is equivalent to
the bound \(S_\rho(T,\omega)\le C_{\rho,\omega}(1+T)\) for every
\(\omega\) and all \(T>0\), by Corollary~\ref{cor:rational}.

\clearpage
\phantomsection

\end{document}